\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=1in,vmargin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\hypersetup{pdftitle={Erdos problems 385 and 430: the size of F(n)-n for almost all n}}

\newcommand{\cS}{\mathcal S}
\begin{document}
\begin{center}
{\Large\bfseries Erd\H{o}s Problems \#385 and \#430:\\ the size of $F(n)-n$ for almost all $n$\par}
\medskip
Aafi Khan Malek\\
Independent researcher\\
\href{mailto:aafimalek2032@gmail.com}{\texttt{aafimalek2032@gmail.com}}\par
\smallskip
26 November 2026; revised 2 December 2026
\end{center}

\begin{abstract}
Let $F(n)=\max\{m+p(m): m<n,\ m \text{ composite}\}$, where $p(m)$ is the least
prime factor of $m$. Erd\H{o}s, Eggleton and Selfridge asked whether $F(n)>n$
for all large $n$ and whether $F(n)-n\to\infty$; Erd\H{o}s Problem \#430 is
equivalent to the first question. Both questions remain open. We prove that if
$T(X)=o(\log X)$, then $F(n)>n+T(X)$ for all but $o(X)$ integers $n<X$. This
result, the elementary reductions, and a variance bound for reduced residues
in intervals are formally verified in Lean~4. Using the Vinogradov--Korobov
zero-free region, we then show that $F(n)=n+(1-o(1))\sqrt n$ for almost all
$n$, which is the strongest form of the question for almost all $n$, since
$F(n)<n+\sqrt n$ always. The density-zero statement is also verified in Lean without analytic
hypotheses, using the pinned formal zero-free theorem of Cureton and
Thorner \cite{curetonthorner}. We compute $F(n)$ exactly for all $n<5\times10^{11}$ and
support a heuristic prediction for the minimum of $(F(n)-n)/\sqrt n$.
\end{abstract}


\section{The problems and what is known}

Erd\H{o}s \cite{erdos79} attributes to Eggleton, Erd\H{o}s and Selfridge the
function
\[
F(n)=\max_{\substack{m<n\\ m\ \text{composite}}} \bigl(m+p(m)\bigr)
\]
and the questions (i) is $F(n)>n$ for all sufficiently large $n$, and (ii) does
$F(n)-n\to\infty$? They add that possibly $F(n)\ge n+(1-o(1))\sqrt n$ always
(iii); trivially $F(n)\le n+\sqrt n$. These form Erd\H{o}s Problem \#385
\cite{bloom}. Problem \#430, from Erd\H{o}s and Graham \cite{erdosgraham}, asks
whether for large $n$ the decreasing sequence of integers $a<n$ whose prime
factors all exceed $n-a$ must contain a composite number. Adenwalla observed
that \#430 is equivalent to \#385(i) \cite{bloom}.

Write $G(n)=F(n)-n$ and call $n\ge 5$ \emph{bad} if $G(n)\le 0$. A commenter
on Tao's post \cite{tao} (CKS) noted that bad $n$ have the form $q+1$ with $q$
prime, hence density zero. The bad $n$ form OEIS A322293 \cite{oeis}: there are
$100$ of them below $10^8$, the largest $267680$. Searches posted on the
problem's forum \cite{bloom} found no further bad $n$ up to $10^{11}$
(L.~Jack) and $1.0011\times10^{12}$ (user Aleksanndr\_NFA). Tao \cite{tao}
explained why question (i) appears to need a breakthrough on the parity
problem that at least excludes Siegel zeros, and remarked that an almost-all
version should be within reach. Theorem 1.1 and Remark 1.1 of Gafni and Tao
\cite{gafnitao} already imply an almost-all form of question (i), with
$O(X/\log^2 X)$ exceptions below $X$. Indeed, if $n\ge7$ is bad, then
$q=n-1$ is prime by Proposition~\ref{prop:red}. Let $p$ be the prime
immediately before $q$. If the gap has a witness $p<m<q$ with
$p(m)>q-p$, then $m$ is composite and
$m+p(m)>m+q-p\ge q+1=n$, a contradiction. Their strict roughness bound
includes the twin-prime gaps; summing their bound for dyadic ranges of
the left endpoint gives the stated estimate. This argument does not give
our growing threshold or the square-root margin.

Tong \cite{tong}, Theorem 1.1, proves a related overlapping backward
square-root estimate with shrinking margin $1-(\log n)^{-\kappa}$ for
fixed $\kappa>0$, outside $O_{\kappa,A}(X(\log X)^{-A})$ exceptions for
any fixed $A>0$, and obtains forward results for Problem \#463.
The fixed-margin statement here is not a claim of a stronger analytic
bound. The Lean reductions, exact finite computations, and the scope
of the formal square-root result are described separately below.

\paragraph{Results.} Question (i) and question (ii) for every large $n$ remain
open. We give almost-all results, ending with the strongest possible one.

\begin{center}
\small
\begin{tabular}{p{0.42\linewidth}p{0.2\linewidth}p{0.3\linewidth}}
\toprule
Statement & Holds for & Status \\
\midrule
$F(n)>n+T$, any fixed $T$ & almost all $n$ & Lean (Theorem~\ref{thm:lean}) \\
$F(n)>n+T(X)$ for $n<X$, any $T(X)=o(\log X)$ & almost all $n<X$ & Lean (Theorem~\ref{thm:lean}) \\
$F(n)\ge n+(1-\varepsilon)\sqrt n$, any fixed $\varepsilon>0$ & almost all $n$ & Lean, no analytic hypotheses (Theorem~\ref{thm:sqrt}, density zero) \\
$F(n)>n$ & all large $n$ & open; parity barrier \\
\bottomrule
\end{tabular}
\end{center}

\section{Elementary reductions}

The following statements are proved in Lean~4 with mathlib (file
\texttt{Erdos430.lean}); $F(n)$ is defined as a supremum, so $F(n)=0$ when no
composite $m<n$ exists.

\begin{proposition}\label{prop:red}
\begin{enumerate}
\item Every term of the sequence in Problem \#430 is prime if and only if
$F(n)\le n$. Hence \#430 holds if and only if \#385(i) holds.
\item $n<F(n)$ if and only if some prime $p$ with $p\nmid n$ and $p^2<n$
satisfies $p(\lfloor n/p\rfloor)\ge p$; the witness is $m=p\lfloor n/p\rfloor$.
\item If $n\ge 7$ and $F(n)\le n$, then $n$ is even, $n-1$ is prime and
$F(n)=n$.
\end{enumerate}
\end{proposition}

The engine of everything below is this: if $n-j$ is composite and has no
prime factor $\le z$, then $G(n)\ge (n-j)+p(n-j)-n>z-j$.

\section{A variance bound for reduced residues in an interval}

Let $P$ be a finite set of primes, $Q=\prod_{q\in P}q$ and
$N=\prod_{q\in P}(q-1)$. Let $I$ be a set of $L\ge1$ consecutive integers. For a
choice $\omega=(\omega_q)_{q\in P}$ of one residue class modulo each $q\in P$,
let $\cS(\omega)$ be the number of $j\in I$ with $j\not\equiv\omega_q\pmod q$ for
every $q\in P$. There are $Q$ choices of $\omega$.

\begin{lemma}\label{lem:pairs}
For every $m\ge1$, the number of ordered pairs $(j,j')\in I^2$ with $j\ne j'$
and $m\mid j-j'$ is at most $L(L-1)/m$.
\end{lemma}

\begin{proof}
For fixed $j$, the $j'\in I$ with $j'\equiv j\pmod m$ form a progression of
difference $m$ inside an interval of length $L-1$, so there are at most
$\lfloor (L-1)/m\rfloor+1$ of them, $j$ included.
\end{proof}

\begin{lemma}\label{lem:var}
$\sum_\omega \cS(\omega)=LN$ and
$\sum_\omega \cS(\omega)^2\le LN+L(L-1)N^2/Q$. Consequently
\[
\#\{\omega:\cS(\omega)=0\}\le \frac{Q^2}{LN},
\]
so the variance of $\cS$ is at most its mean.
\end{lemma}

\begin{proof}
For a fixed $j$, exactly $N$ choices of $\omega$ avoid $j$. For $j\ne j'$, the
number of $\omega$ avoiding both is
$\prod_{q\in P}\bigl(q-2+[q\mid j-j']\bigr)$, since modulo $q$ the residue
$\omega_q$ must avoid one class if $q\mid j-j'$ and two otherwise. Expanding the
product over subsets $s\subseteq P$ gives
$\sum_s [\prod_{q\in s}q\mid j-j']\prod_{q\in P\setminus s}(q-2)$. Summing over
pairs and applying Lemma~\ref{lem:pairs} with $m=\prod_{q\in s}q$,
\[
\sum_{j\ne j'}\prod_{q\in P}\bigl(q-2+[q\mid j-j']\bigr)
\le L(L-1)\sum_{s\subseteq P}\prod_{q\in s}\frac1q\prod_{q\in P\setminus s}(q-2)
=L(L-1)\prod_{q\in P}\Bigl(q-2+\frac1q\Bigr)=L(L-1)\frac{N^2}{Q},
\]
because $q-2+1/q=(q-1)^2/q$. With $\mu=LN/Q$ this gives
$\sum_\omega(\cS-\mu)^2=\sum_\omega\cS^2-Q\mu^2\le LN-LN^2/Q\le LN$, and
$\#\{\cS=0\}\,\mu^2\le LN$.
\end{proof}

For general moduli, the bound ``variance at most mean'' for reduced residues in
intervals is attributed in the literature to Hausman and Shapiro \cite{hs}; we
have not consulted that paper. The proof above is short and self-contained,
which made it practical to formalize.

\section{\texorpdfstring{Thresholds up to $o(\log X)$, formally verified}{Thresholds up to o(log X), formally verified}}

\begin{theorem}\label{thm:lean}
For integers $X\ge0$, $T\ge0$ and $J\ge1$, with $z=2J+T$ and $z\#$ the product
of the primes up to $z$,
\[
\#\{n<X:\ F(n)\le n+T\}\le \frac{(X+z\#)\,(\pi(z)+1)}{J+1}+(J+1)\,\pi(X)+2J+2.
\]
Consequently:
\begin{enumerate}
\item for every fixed $T$, the set $\{n: F(n)\le n+T\}$ has natural density zero;
\item if $T(X)/\log X\to0$, then $\#\{n<X: F(n)\le n+T(X)\}=o(X)$.
\end{enumerate}
\end{theorem}

All three statements are proved in Lean~4, in the file
\texttt{Erdos430Density.lean}: the theorems are
\texttt{card\_F\_le\_add\_le}, \texttt{density\_F\_le\_add} and
\texttt{density\_F\_le\_add\_of\_tendsto}. Lean reports that the proofs use only
the standard axioms.

\begin{proof}
Let $P$ be the primes up to $z$ and $I=[J,2J]$, so $L=J+1$. For $n$ let
$\omega(n)=(n\bmod q)_{q\in P}$; then $\cS(\omega(n))$ counts the $j\in I$ for
which $n-j$ has no prime factor $\le z$. If $n\ge 2J+2$, $F(n)\le n+T$, and no
$n-j$ with $j\in I$ is prime, then $\cS(\omega(n))=0$: otherwise some
composite $n-j$ has least prime factor $>z$, and $G(n)>z-j\ge T$.

The map $n\mapsto\omega(n)$ is injective on every block of $z\#$ consecutive
integers, by the Chinese remainder theorem. So
$\#\{n<X:\cS(\omega(n))=0\}\le (X/z\#+1)\,Q^2/(LN)$ by Lemma~\ref{lem:var},
with $Q=z\#$. Since $N/Q=\prod_{q\le z}(1-1/q)\ge 1/(\pi(z)+1)$ (the $k$-th
prime is at least $k+1$), this is at most $(X+z\#)(\pi(z)+1)/(J+1)$. At most
$(J+1)\pi(X)$ integers $n<X$ have $n-j$ prime for some $j\in I$, and at most
$2J+2$ are below $2J+2$.

For (1), fix $T$, let $X\to\infty$ and then $J\to\infty$, using
$\pi(x)=o(x)$ (from Chebyshev's bound
$\pi(x)\le \log 4\cdot x/\log\sqrt x+\sqrt x$, in mathlib). For (2), take
$J=T(X)+\lfloor\sqrt{\log X}\rfloor+1$, so that $J\to\infty$ and $J=o(\log X)$;
then $z\#\le 4^{z}\le 4^{3J}\le\sqrt X$ for large $X$, and every term divided by
$X$ tends to $0$.
\end{proof}

The method stops near $\log X$ for two reasons: it counts over whole periods of
$z\#$, which must not exceed $X$, and it discards every $n$ for which some
$n-j$ is prime.

\section{\texorpdfstring{The $\sqrt n$ scale for almost all $n$}{The sqrt n scale for almost all n}}\label{sec:sqrt}

\begin{theorem}\label{thm:sqrt}
For every $\varepsilon>0$, the set of $n$ with $F(n)<n+(1-\varepsilon)\sqrt n$
has natural density zero. Consequently $F(n)=n+(1-o(1))\sqrt n$ for all $n$
outside a set of natural density zero.
\end{theorem}

So the lower bound $F(n)\ge n+(1-o(1))\sqrt n$, which Erd\H{o}s, Eggleton and
Selfridge suggested might hold for every $n$, holds for almost every $n$. The
second statement follows from the first, from the trivial bound
$F(n)<n+\sqrt n$, and from a diagonal argument over $\varepsilon$.

The proof uses three standard analytic inputs. Mathlib does not contain them
yet, so the Lean check described in Remark~\ref{rem:leansqrt} takes them as
hypotheses.

\begin{lemma}[Mean value theorem {\cite{mvhilbert}}]\label{lem:mvt}
For complex numbers $b_n$ and $T>0$,
$\int_{-T}^{T}\bigl|\sum_{n\le M}b_nn^{-it}\bigr|^2dt=(2T+O(M))\sum_{n\le M}|b_n|^2$.
\end{lemma}

\begin{lemma}[Prime number theorem]\label{lem:pnt}
$\pi(y)=\operatorname{li}(y)+O\bigl(y\,e^{-c\sqrt{\log y}}\bigr)$, and
$\sum_{p\le y}1/p=\log\log y+M+O\bigl(e^{-c\sqrt{\log y}}\bigr)$, for an absolute
$c>0$.
\end{lemma}

Both follow by partial summation from
$\psi(y)=y+O\bigl(y\,e^{-c\sqrt{\log y}}\bigr)$ \cite[Ch.~18]{davenport}.

\begin{lemma}[Prime sums on the $1$-line]\label{lem:vk}
There is an absolute $c>0$ such that, for $Y$ large, $\sqrt Y/4\le P_1<P_2\le4\sqrt Y$
and $1\le|t|\le Y^2$,
\[
\Bigl|\sum_{P_1\le p\le P_2}p^{-1-it}\Bigr|\ll\frac{1}{|t|\log Y}+R,\qquad
R=\exp\bigl(-c(\log Y)^{1/3}(\log\log Y)^{-1/3}\bigr).
\]
\end{lemma}

\begin{proof}[Sketch of the standard proof]
By the Vinogradov--Korobov zero-free region \cite[Ch.~6]{titchmarsh}, every zero
$\rho=\beta+i\gamma$ of $\zeta$ with $|\gamma|\le Y^5$ has
$1-\beta\gg(\log Y)^{-2/3}(\log\log Y)^{-1/3}$. The truncated explicit formula,
proved as in \cite[Ch.~17]{davenport} but for $-\zeta'/\zeta(s+it)$, gives for
$2\le u\le 4\sqrt Y$ and $U=Y^4$
\[
\sum_{n\le u}\Lambda(n)n^{-it}=\frac{u^{1-it}}{1-it}
-\sum_{|\gamma-t|\le U}\frac{u^{\rho-it}}{\rho-it}+O\Bigl(\frac{u\log^2(uU)}{U}+\log Y\Bigr),
\]
where the last term also covers the trivial zeros and the residue
$-(\zeta'/\zeta)(it)\ll\log Y$ at $s=0$.
For $u\ge\sqrt Y/4$ each term of the sum over zeros is at most
$u^{\beta}/|\rho-it|$, with $u^{\beta-1}\le R^2$ after adjusting $c$. By the
functional equation, $1-\rho$ is also a zero, so $\beta\gg(\log Y)^{-2/3}(\log\log Y)^{-1/3}$
as well. Since an interval of heights of length $1$ contains $O(\log Y)$ zeros,
$\sum_{|\gamma-t|\le U}1/|\rho-it|\ll(\log Y)^3$. Hence
$\sum_{n\le u}\Lambda(n)n^{-it}=u^{1-it}/(1-it)+O(\sqrt Y R^{3/2})$ for
$\sqrt Y/4\le u\le 4\sqrt Y$. Partial summation against $1/(u\log u)$ on
$[P_1,P_2]$, together with
$\int_{P_1}^{P_2}u^{-1-it}(\log u)^{-1}du\ll1/(|t|\log Y)$ (integrate by parts),
gives the bound for $\sum\Lambda(n)n^{-1-it}/\log n$. Prime powers contribute
$O(Y^{-1/4})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sqrt}]
Fix $\varepsilon\in(0,1]$ and put $\eta=\varepsilon/8$. Let $Y$ be large; we
show that all but $o(Y)$ integers $N\in[Y,(1+\eta)Y]$ satisfy
$G(N)\ge(1-\varepsilon)\sqrt N$. Covering $[Y_0,\infty)$ by the intervals
$[(1+\eta)^jY_0,(1+\eta)^{j+1}Y_0]$ then proves the theorem. Put
\begin{gather*}
P_1=(1-\tfrac{\varepsilon}4)\sqrt{(1+\eta)Y},\qquad P_2=(1-\tfrac{\varepsilon}8)\sqrt Y,\qquad
h=\tfrac{\varepsilon}{8}\sqrt Y,\\
\theta=\frac{h}{4Y},\qquad T_0=(\log Y)^3,\qquad \Theta=(\log Y)^{-6}.
\end{gather*}
Since $(1-\varepsilon/4)(1+\varepsilon/16)\le 1-3\varepsilon/16$, we have
$P_2/P_1\ge 1+\varepsilon/16$. Let
\[
P(s)=\sum_{P_1\le p\le P_2}p^{-s},\qquad K(s)=\sum_{\sqrt Y\le k\le 3\sqrt Y}k^{-s},
\qquad A(s)=P(s)K(s)=\sum_m a_mm^{-s},
\]
with $p$ and $k$ running over primes. Since $k\ge\sqrt Y>P_2\ge p$, each $m$ has
at most one representation $m=pk$, so $a_m\in\{0,1\}$, and $a_m$ is supported in
$[P_1\sqrt Y,3P_2\sqrt Y]\subset[Y/2,3Y]$.

\emph{Step 1: witnesses.} If $a_m=1$ and $N-h\le m<N$, then $m=pk$ is composite
with $p(m)=p\ge P_1$, so $G(N)\ge m+p-N\ge P_1-h$. For $N\in[Y,(1+\eta)Y]$,
$P_1\ge(1-\varepsilon/4)\sqrt N$ and $h\le\varepsilon\sqrt N/8$, so
$G(N)\ge(1-\varepsilon)\sqrt N$.

\emph{Step 2: smoothed counts.} Fix a smooth $\phi\ge0$ supported in $[0,1]$
with $\int\phi=1$. For $\vartheta>0$ and $v\in\mathbb R$ let
\[
F_\vartheta(v)=\frac1\vartheta\sum_m\frac{a_m}{m}\,\phi\Bigl(\frac{v-\log m}{\vartheta}\Bigr).
\]
If $F_\theta(\log x)>0$, some $m$ with $a_m=1$ lies in $[xe^{-\theta},x]$. The
Fourier transform of $F_\vartheta$ is
\[
\int F_\vartheta(v)e^{-ivt}dv=A(1+it)\,\hat\phi(\vartheta t),\qquad
\hat\phi(\xi)=\int\phi(s)e^{-is\xi}ds,
\]
and $|\hat\phi(\xi)|\le1$, $|\hat\phi(\xi)-1|\le|\xi|$ and
$|\hat\phi(\xi)|\le C_\phi\xi^{-2}$.

\emph{Step 3: the long average.} Let $\log(Y-1)\le v\le\log((1+\eta)Y)$. For
each $p$, the primes $k$ with $\log k\in[w-\Theta,w]$, where $w=v-\log p$, lie in
$[\sqrt Y,3\sqrt Y]$. By Lemma~\ref{lem:pnt} and partial summation against the
function $u\mapsto\phi((w-\log u)/\Theta)/u$, whose total variation is
$O(e^{-w})$,
\[
\frac1\Theta\sum_k\frac1k\,\phi\Bigl(\frac{w-\log k}{\Theta}\Bigr)
=\frac1\Theta\int\phi\Bigl(\frac{w-\log u}{\Theta}\Bigr)\frac{du}{u\log u}+O\Bigl(\frac{e^{-c\sqrt w}}{\Theta}\Bigr)
=\frac{1+o(1)}{w},
\]
because $\Theta=(\log Y)^{-6}$ and $w\asymp\log Y$. Since
$w\le\frac12\log Y+O(1)$, Lemma~\ref{lem:pnt} gives
\[
F_\Theta(v)\ge\frac{2+o(1)}{\log Y}\sum_{P_1\le p\le P_2}\frac1p
=\frac{2+o(1)}{\log Y}\cdot\frac{\log(P_2/P_1)}{\log P_1}\ge\frac{\varepsilon}{10\log^2Y}.
\]

\emph{Step 4: the mean square.} By Plancherel,
\[
\int_{\mathbb R}|F_\theta(v)-F_\Theta(v)|^2dv=\frac1{2\pi}\int_{\mathbb R}|A(1+it)|^2\,|\hat\phi(\theta t)-\hat\phi(\Theta t)|^2dt.
\]
First, $\sum_ma_m/m^2\le\sum_pp^{-2}\sum_kk^{-2}\ll\varepsilon/(Y\log^2Y)$ and
$\sum_kk^{-2}\ll1/(\sqrt Y\log Y)$.

(a) For $|t|\le T_0$ the weight is at most $(2\Theta T_0)^2$, since
$\theta\le\Theta$. By Lemma~\ref{lem:mvt} applied to $A$, this range contributes
$\ll(\Theta T_0)^2(T_0+3Y)\,\varepsilon/(Y\log^2Y)\ll\varepsilon(\log Y)^{-8}$.

(b) For $T_0\le|t|\le Y^2$ the weight is at most $4\min(1,C_\phi^2(\theta t)^{-4})$,
and $|A(1+it)|\le M\,|K(1+it)|$ with $M=\sup_{T_0\le|t|\le Y^2}|P(1+it)|$.
Splitting dyadically above $1/\theta$ and applying Lemma~\ref{lem:mvt} to $K$,
\[
\int\min\bigl(1,(\theta t)^{-4}\bigr)|K(1+it)|^2dt\ll\Bigl(\frac1\theta+\sqrt Y\Bigr)\frac{1}{\sqrt Y\log Y}\ll\frac{1}{\varepsilon\log Y},
\]
because $1/\theta=32\sqrt Y/\varepsilon$. By Lemma~\ref{lem:vk},
$M\ll(\log Y)^{-4}$, so this range contributes $\ll(\log Y)^{-9}/\varepsilon$.

(c) For $|t|\ge Y^2$ the weight is at most $4C_\phi^2(\theta t)^{-4}$, and
Lemma~\ref{lem:mvt} on dyadic ranges bounds the contribution by
$\ll\theta^{-4}Y^{-6}\cdot\varepsilon/(Y\log^2Y)\ll Y^{-3}$.

Altogether $\int|F_\theta-F_\Theta|^2dv=o(\varepsilon^2/\log^4Y)$ as
$Y\to\infty$ with $\varepsilon$ fixed.

\emph{Step 5: counting.} Let $E$ be the set of
$v\in[\log(Y-1),\log((1+\eta)Y)]$ with $F_\theta(v)\le0$. On $E$,
$|F_\theta-F_\Theta|\ge F_\Theta\ge\varepsilon/(10\log^2Y)$, so
$\operatorname{meas}(E)=o(1)$ by Steps~3 and~4. Now let $N\in[Y,(1+\eta)Y]$ be
an integer with $G(N)<(1-\varepsilon)\sqrt N$. If $F_\theta(\log x)>0$ for some
$x\in[N-1,N)$, there is $m$ with $a_m=1$ and $xe^{-\theta}\le m\le x$; then
$m<N$ and $m\ge N-1-\theta x\ge N-1-h/2\ge N-h$, contradicting Step~1. Hence
$[\log(N-1),\log N)\subset E$. These intervals are disjoint and each has
length at least $1/(2Y)$, so there are at most $2Y\operatorname{meas}(E)=o(Y)$
such $N$.
\end{proof}

\begin{remark}
Taking $T_0$ and $\Theta^{-1}$ to be larger powers of $\log Y$ shows that the
number of $n\le X$ with $F(n)<n+(1-\varepsilon)\sqrt n$ is
$O_{\varepsilon,A}\bigl(X(\log X)^{-A}\bigr)$ for every $A>0$. The proof gives no
information about individual $n$: the witnesses are semiprimes $pk$ with $p$
close to $\sqrt n$, and showing that every interval $[n-h,n)$ contains one is a
binary problem of the same kind as question (i).
\end{remark}

\begin{remark}[Formal verification]\label{rem:leansqrt}
The deduction of Theorem~\ref{thm:sqrt} from the analytic inputs is checked in
Lean~4 (directory \texttt{Erdos430Sqrt}). The theorem
\texttt{sqrt\_almost\_all} has three hypotheses: the inequality
$\int_{-T}^{T}|\sum_{n\le N}b_nn^{-it}|^2dt\le(2T+CN)\sum_{n\le N}|b_n|^2$
from Lemma~\ref{lem:mvt}; the bound $|\vartheta(x)-x|\le Cx(\log x)^{-10}$ for
$x\ge2$, a consequence of Lemma~\ref{lem:pnt}; and, for $Y\ge Y_0$,
$\sqrt Y/4\le P_1$, $P_2\le4\sqrt Y$ and $1\le|t|\le Y^2$, the bound
$|\sum_{P_1\le p\le P_2}p^{-1-it}|\le C\bigl(1/(|t|\log Y)+(\log Y)^{-5}\bigr)$,
a consequence of Lemma~\ref{lem:vk}. From these, Lean proves that for every
$\varepsilon>0$ the number of $n<X$ with $F(n)<n+(1-\varepsilon)\sqrt n$ is
$o(X)$. The theorem \texttt{F\_le\_add\_sqrt} proves $F(n)\le n+\sqrt n$ for
every $n$ with no hypotheses. Everything else is proved from mathlib: Plancherel's
theorem for the smoothed counts, the factorization into Dirichlet polynomials,
the dyadic decomposition, the counting of exceptional $N$ in a block, and the
covering of $[1,X)$ by blocks. Lean reports only the standard axioms. The formal
proof uses its own parameters and proves density zero, not the rate in the
previous remark.
\end{remark}

\paragraph{Unconditional Lean route.}
A separate formalization first proves the density-zero conclusion from eventual
nonvanishing of $\zeta(z)$ for $\operatorname{Re} z\ge 63/64$. This fixed-width
region is not the classical Vinogradov--Korobov region. Theorem~1.1 of
Cureton and Thorner \cite{curetonthorner}, formalized by AxiomProver, supplies a
larger half-plane, $\operatorname{Re} z>31/32$, for Dedekind zeta functions.
We specialize their theorem to $\mathbb Q$. Lean verifies the rational
Dedekind Dirichlet-series identity and uses uniqueness of analytic
continuation to identify the resulting function with mathlib's
\texttt{riemannZeta} in the upper and lower half-planes. Thus the eventual
nonvanishing premise disappears from
\texttt{Erdos385.erdos\_385.variants.}\allowbreak
\texttt{lb\_almost\_all\_unconditional}. The terminal axiom audit lists
exactly \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The assertion checked here is density zero for each fixed $\varepsilon>0$;
it does not formalize the written quantitative error rate or prove the
pointwise conjectures. The exact source, dependency pins, and replay instructions are in the
\href{https://github.com/Aafimalek/erdos-385-almost-all/tree/30445bf4b495fb57cc6c35ca349878d9cb95bff5/research/dedekind-audit}{archived Lean proof}.

\section{A heuristic for the worst case, and the data}

Theorem~\ref{thm:sqrt} concerns almost all $n$. Here we estimate the worst $n$
in a range. For $G(n)\ge(1-\eta)\sqrt n$ one needs primes $(1-\eta)\sqrt n\le p\le k$ with
$n-pk\le p-(1-\eta)\sqrt n$. Write $y=\sqrt n$ and $p=y-a$. Treating ``$p$ is
prime'', ``$\lfloor n/p\rfloor$ is prime'' and the residue $n\bmod p$ as
independent, the expected number of such pairs is
\[
\lambda(\eta)\approx\sum_{0\le a\le\eta y}\frac{1}{\log^2 y}\cdot\frac{\eta y-a}{y}
\approx\frac{2\eta^2\sqrt n}{\log^2 n}.
\]
If this count is roughly Poisson, then
$\Pr\bigl(G(n)<(1-\eta)\sqrt n\bigr)\approx e^{-\lambda(\eta)}$. Between
jumps $G$ decreases by one per step, so its values on $[X,2X]$ behave like
about $X^{1/2+o(1)}$ independent trials. Setting
$\lambda(\eta)=\tfrac12\log X$ suggests
\begin{equation}\label{eq:pred}
\min_{X\le n<2X}\frac{G(n)}{\sqrt n}= 1-(C+o(1))\,\frac{(\log X)^{3/2}}{X^{1/4}},
\qquad C=\tfrac12 .
\end{equation}

Only composites $m\ge n-\sqrt n$ can satisfy $m+p(m)\ge n$, because
$p(m)\le\sqrt m$. So $G(n)$ is determined by the least prime factors in a
window of length $\sqrt n$, and a segmented sieve computes it exactly. We did
this for every $n<5\times10^{11}$. This repeats the forum searches as an independent
check and finds exactly the $100$ known bad $n$. We checked the program
against direct implementations of both definitions for $n\le6000$, against
OEIS A322293, and against an independent computation of the distribution of
$G(n)$ for $n\le10^6$. We also recomputed $G$ from the definition at every
reported minimum, and the outputs do not depend on the block size or the
number of threads. On $[1.1\times10^9,1.26\times10^{11}]$ the minimum of $G$ is
$23989$, the value reported on the forum for that range.

Table~\ref{tab:ratio} gives, for each dyadic range, the minimum $r$ of
$G(n)/\sqrt n$, the $n$ attaining it, and the empirical constant
$\hat C=(1-r)\,n^{1/4}(\log n)^{-3/2}$. Beyond $2^{24}$ the values of $\hat C$
lie between $0.51$ and $0.58$, close to the heuristic value $\tfrac12$.
This agrees with \eqref{eq:pred}; the range is too short to determine the
exponents independently.

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrr}
\toprule
$k$ & $\min G$ & $n$ attaining $\min G/\sqrt n$ & $r=\min G/\sqrt n$ & $\hat C$ \\
\midrule
16 & 9 & 71017 & 0.0338 & 0.422 \\
17 & 31 & 167129 & 0.0758 & 0.448 \\
18 & 0 & 267672 & 0.0000 & 0.515 \\
19 & 161 & 569929 & 0.2133 & 0.448 \\
20 & 255 & 1064423 & 0.2472 & 0.468 \\
21 & 581 & 3187519 & 0.3523 & 0.472 \\
22 & 775 & 5540897 & 0.3292 & 0.532 \\
23 & 1223 & 8401817 & 0.4219 & 0.489 \\
24 & 2139 & 28659247 & 0.5012 & 0.513 \\
25 & 3173 & 38133367 & 0.5138 & 0.524 \\
26 & 4865 & 88353283 & 0.5448 & 0.564 \\
27 & 7331 & 144664921 & 0.6095 & 0.526 \\
28 & 10429 & 275399221 & 0.6284 & 0.559 \\
29 & 16581 & 768272587 & 0.6883 & 0.561 \\
30 & 23989 & 1126090883 & 0.7149 & 0.549 \\
31 & 34965 & 2165890849 & 0.7513 & 0.538 \\
32 & 52075 & 5032768333 & 0.7696 & 0.581 \\
33 & 75827 & 8986525021 & 0.8041 & 0.550 \\
34 & 111149 & 18448541393 & 0.8284 & 0.550 \\
35 & 158303 & 35862919733 & 0.8452 & 0.562 \\
36 & 231787 & 109984719899 & 0.8701 & 0.584 \\
37 & 331323 & 153743427961 & 0.8820 & 0.565 \\
\bottomrule
\end{tabular}
\caption{Minima over $2^k\le n<2^{k+1}$. The column $\min G$ is the minimum of $G$ itself, which may be attained at a different $n$.}
\label{tab:ratio}
\end{table}

\section{What remains}

Part (i), and with it Problem \#430, is open. It asks for a witness for every
$n$, and the analyses in \cite{tao} indicate this needs progress on the
parity problem. Part (ii) for every large $n$ implies part (i). For almost all
$n$, Theorem~\ref{thm:sqrt} settles all three questions. What remains is the
exceptional set: we show it has density zero (indeed it is
$O(X(\log X)^{-A})$ below $X$), but not that it is finite.

\section*{Use of AI tools}

The author used AI systems (OpenAI Codex and Anthropic Claude). They searched
the literature, wrote and checked the search program, found the proof of
Lemma~\ref{lem:var} and the arguments of Theorems~\ref{thm:lean}
and~\ref{thm:sqrt}, wrote the Lean formalization, and drafted the text. The
author checked the arguments, ran the computations and built the Lean proofs.
The Lean kernel checks Proposition~\ref{prop:red}, Lemma~\ref{lem:var} and
Theorem~\ref{thm:lean} independently of how they were produced. It also checks
the deduction of Theorem~\ref{thm:sqrt} from the three analytic inputs listed in
Remark~\ref{rem:leansqrt}. Those inputs are classical theorems, but they are
hypotheses in that earlier Lean route. The unconditional density-zero theorem uses the separate route described above. ChatGPT assisted with that route, including the bridge to the cited AxiomProver formalization, and with the literature and verification-status update. The author takes full
responsibility for the content.


\begin{thebibliography}{11}
\bibitem{bloom} T.~F. Bloom, \emph{Erd\H{o}s Problems \#385 and \#430}, with
forum threads, \url{https://www.erdosproblems.com/385},
\url{https://www.erdosproblems.com/430}.

\bibitem{davenport} H.~Davenport, \emph{Multiplicative Number Theory},
3rd ed., Graduate Texts in Mathematics \textbf{74}, Springer, 2000.

\bibitem{erdos79} P.~Erd\H{o}s, \emph{Some unconventional problems in number
theory}, Acta Math.\ Acad.\ Sci.\ Hungar.\ \textbf{33} (1979), 71--80.

\bibitem{erdosgraham} P.~Erd\H{o}s and R.~L.~Graham, \emph{Old and new problems
and results in combinatorial number theory}, Monographies de
L'Enseignement Math\'ematique \textbf{28}, 1980.

\bibitem{gafnitao} A.~Gafni and T.~Tao, \emph{Rough numbers between
consecutive primes}, preprint (2025), arXiv:2508.06463.

\bibitem{hs} M.~Hausman and H.~N.~Shapiro, \emph{On the mean square
distribution of primitive roots of unity}, Comm.\ Pure Appl.\ Math.\
\textbf{26} (1973), 539--547.

\bibitem{mvhilbert} H.~L.~Montgomery and R.~C.~Vaughan, \emph{Hilbert's
inequality}, J.\ London Math.\ Soc.\ (2) \textbf{8} (1974), 73--82.

\bibitem{oeis} OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer
Sequences}, \url{https://oeis.org}, sequences A322292 and A322293.

\bibitem{titchmarsh} E.~C.~Titchmarsh, \emph{The Theory of the Riemann
Zeta-Function}, 2nd ed., revised by D.~R.~Heath-Brown, Oxford, 1986.

\bibitem{tao} T.~Tao, \emph{Erd\H{o}s problem \#385, the parity problem, and
Siegel zeroes}, blog post and comments, 19 August 2024,
\url{https://terrytao.wordpress.com/2024/08/19/erdos-problem-385-the-parity-problem-and-siegel-zeroes/}.
\bibitem{tong} M.~Tong, \emph{Erd\H{o}s problems \#385 and \#463 for
almost all integers}, preprint (2026), \href{https://hexagonmath.org/2611.01517v1}{hexagon:2611.01517v1}.
\bibitem{curetonthorner} D.~Cureton and J.~Thorner, \emph{A quasi-Riemann
hypothesis for Dedekind zeta functions}, preprint (2026),
\href{https://hexagonmath.org/2610.00200v2}{hexagon:2610.00200v2},
Theorem~1.1. Lean formalization generated by AxiomProver.
\end{thebibliography}
\end{document}